\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{xurl}
\usepackage{cleveref}

\hypersetup{pdftitle={Peak excitation versus pulse count in balanced Gaussian pair control},pdfauthor={Mark Gladden},pdfsubject={Gaussian pair control and finite number cutoffs}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Arg}{Arg}
\DeclareMathOperator{\asinh}{arsinh}
\DeclareMathOperator{\Dom}{Dom}

\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\HH}{\mathcal H}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\vac}{\Omega}
\newcommand{\tp}{\tau_P}
\newcommand{\Epk}{E_*}
\newcommand{\Eout}{E_{\rm out}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\code}[1]{\texttt{\small #1}}
\title{Peak excitation versus pulse count\\in balanced Gaussian pair control}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{26 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A Gaussian pulse sequence can return arbitrarily close to the oscillator vacuum while retaining a finite vacuum phase. We quantify the intermediate excitation required when each pulse is a real diagonal single-quadrature shear and the vacuum generator means balance. For modes weighted by \(k\ge K>0\), \(m\) pulses and final principal vacuum phase \(\phi\), the maximum prefix occupation \(\Epk\) of \(H_r=\sum_k k n_k\) satisfies \(\Epk\ge K|\phi|/(16\pi m)\). An eight-pulse doubled commutator repeated \(n\) times has \(\Epk=\Theta(K/n)\), with outgoing occupation \(O(K^{-2}n^{-2})\) on a shell containing \(\Theta(K)\) modes. Its vacuum multiplier tends to \(e^{-2\ii\lambda^2/s^2}\); it attains the lower-bound order when the target principal phase stays away from zero. Inserting the same hard low-occupation projection after every pulse instead gives a positive success amplitude tending to \(e^{-2\lambda^2/s^2}\), with survival probability tending to \(e^{-4\lambda^2/s^2}\). We also examine finite number cutoffs for the associated pair response. A sharp total-number ceiling removes a coherent raising norm and can reverse the response even for states converging to vacuum with vanishing mean number. Capping the pair weights yields an explicit finite-cutoff lower bound using one number moment, without requiring a number-diagonal admitted projection. The peak and limiting results are analytic; the supplied Lean companion checks specified finite algebraic statements. The oscillator normalization is motivated by a reduced null-cone model, while a physical source, clock selection and calibrated phase reference remain separate assumptions.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize
Exact formal scope and the status of supplied verification evidence appear in Section~\ref{sec:formal}.
\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
Returning a bosonic system to its vacuum does not reveal how strongly it was excited during a control sequence. A closed or nearly closed Gaussian operation can retain a phase while its final occupation becomes small. To distinguish these observations, we ask how the largest intermediate weighted occupation depends on the number of available pulses, under an explicit restriction on the controls. We then compare one coherent preparation with a sequence in which each pulse is followed by a fixed projection.

Our main result concerns balanced, diagonal quadratic shears applied to a regular oscillator vacuum. The balance condition removes the accumulated vacuum means of the separate generators; no independently programmable scalar phase is supplied. The resulting lower bound scales as \(K/m\), where \(K\) is the smallest mode weight and \(m\) counts actual pulses. A doubled commutator attains this order. Increasing the depth can therefore reduce the peak occupation, while observing only the outgoing occupation misses the resource used by any fixed-depth realization.

Commutator product formulas, cancellation by composed words and repetition are established tools. Childs and Wiebe give recursive constructions and repetition estimates~\cite[Lem.~1, Thm.~2, Sec.~V]{childs_wiebe}; Chen et al.\ improve higher-order formulas and their gate counts~\cite[Secs.~II--III]{chen}. Those costs count elementary exponentials for a prescribed operator-approximation accuracy. We derive the oscillator bounds independently, without importing a bounded-generator error theorem for unbounded shears.

Gaussian vacuum-return control also has close precedents. Fuentes Aguilar studies signal-free oscillator loops that return to vacuum after transient squeezing, with a weak drive read through its final displacement. His sensitivity bounds use signal energy and rapidity along the loop~\cite[Sec.~2, Props.~2--3]{fuentes}. Here the resource is weighted vacuum occupation at every discrete prefix of a balanced diagonal shear word, and the observable is its scalar vacuum amplitude under coherent or repeatedly projected evolution. We make no priority claim for commutator synthesis, Gaussian loops or the quantum Zeno mechanism.

The finite-cutoff question is equally consequential. For a uniformly mixed admitted subspace, a pair-source commutator is the imbalance of rejected raising and lowering strengths. Complement-projector identities and finite trace cancellation already occur in circular dichroism and local-marker theory~\cite{tran,bianco}. In the oscillator model, a sharp ceiling can remove a coherent raising contribution and change the sign. We give explicit controls for that failure and a bounded pair probe whose finite-cutoff response has a certified lower floor from only a first number moment.

The parameter \(s\) can be read as dimensionless corner area in the motivating reduced model. This interpretation does not enter the oscillator proofs. Sections~\ref{sec:model}--\ref{sec:monitor} establish the pulse results; Sections~\ref{sec:response}--\ref{sec:cap} treat response and cutoff fidelity. Section~\ref{sec:physical} identifies the additional requirements for a gravitational interpretation. The supplied formal companion is described separately in Section~\ref{sec:formal}.

\section{Control model and observations}\label{sec:model}
Work in the regular bosonic Fock representation of finitely many selected modes, with possible spectator factors on which all controls act trivially. Write
\begin{equation}\label{eq:model}
\begin{aligned}
\relax[a_k,a_j^\dagger]&=\delta_{kj},&
n_k&=a_k^\dagger a_k,\\
X_{k,\theta}&=e^{-\ii\theta}a_k+e^{\ii\theta}a_k^\dagger,&
Q_{k,\theta}&=\frac{X_{k,\theta}}{\sqrt{2sk}},\\
N&=\sum_k n_k,& H_r&=\sum_k k n_k ,
\end{aligned}
\end{equation}
where \(s>0\) and the mode weights obey \(k\ge K>0\). The vacuum is \(\vac\). The observable \(H_r\) measures weighted radial oscillator occupation above vacuum. It is neither a control-generator norm nor, without an additional identification, physical energy, focusing or a gravitational clock.

A pulse has the form
\begin{equation}\label{eq:pulse}
U_j=e^{\ii G_j},\qquad
G_j=\frac12\sum_k x_{j,k}X_{k,\theta_{j,k}}^2,
\qquad x_{j,k}\in\R .
\end{equation}
Each mode has one quadrature axis in each pulse; the coefficients and axes may change between pulses. All supports are finite. There are no displacements, mode mixing, ancillary systems, intermediate measurements, postselection or independent scalar-phase gates in this control class. A pulse follows its straight shear path \(e^{\ii tG_j}\), \(0\le t\le1\). The theorem counts these pulses, rather than an arbitrary subdivision of a continuous control cost.

Let \(V_j=U_j\cdots U_1\), \(V_0=I\), and define
\begin{equation}\label{eq:resource}
\begin{aligned}
\Epk&=\max_{0\le j\le m}
 \langle V_j\vac,H_r V_j\vac\rangle,\\
\Eout&=\langle V_m\vac,H_r V_m\vac\rangle,\\
\phi&=\Arg\langle\vac,V_m\vac\rangle\in[-\pi,\pi].
\end{aligned}
\end{equation}
At the negative real axis either choice of principal argument has the same magnitude. Every finite Gaussian word here has nonzero vacuum overlap. The word is \emph{balanced} when
\begin{equation}\label{eq:balance}
\sum_{j=1}^m\langle\vac,G_j\vac\rangle
=\frac12\sum_{j,k}x_{j,k}\ \in 2\pi\mathbb Z.
\end{equation}
Paired controls and their exact adjoints satisfy this condition. Adding the same scalar to a generator wherever it appears, with the opposite scalar for its inverse, cancels exactly from such a commutator word. Arbitrarily chosen history phases are a different control model.

We use \(U^\dagger(a,a^\dagger)^{\mathsf T}U=M(U)(a,a^\dagger)^{\mathsf T}\), with
\begin{equation}\label{eq:bog}
M(U)=
\begin{pmatrix}\alpha&\beta\\\bar\beta&\bar\alpha\end{pmatrix},
\quad |\alpha|^2-|\beta|^2=1,\quad
M(UV)=M(U)M(V).
\end{equation}
For a single pulse on one mode,
\begin{equation}\label{eq:single}
\alpha=1+\ii x,\quad \beta=\ii x e^{2\ii\theta},\quad
\langle\vac,e^{\ii xX_\theta^2/2}\vac\rangle
=(1-\ii x)^{-1/2}.
\end{equation}
The last formula follows from a normalized real Gaussian integral and fixes the sign. Along a word the vacuum modulus is
\(\prod_k(1+|\beta_k|^2)^{-1/4}\), and its phase is half the sum of the continuously lifted arguments of \(\alpha_k\). The lift follows the specified pulses from identity. Taking an independent principal square root of the final matrix can lose the sign of the implementer. These are standard metaplectic facts; see Dereziński's finite-dimensional formulas and continuous square-root convention~\cite[Eqs.~(2.18), (3.47), (3.51)]{derezinski}.

A fixed-area scalar phase requires a coherent reference to be observed. Throughout, \(\phi\) is a mathematically specified vacuum amplitude phase. A physical interference experiment and a comparison between differing \(s\) sectors require additional structure discussed in Section~\ref{sec:physical}.

\section{A sharp order for peak excitation}\label{sec:lower}
\begin{theorem}[Peak occupation versus pulse count]\label{thm:lower}
For every balanced \(m\)-pulse word in Section~\ref{sec:model}, with \(m\ge1\),
\begin{equation}\label{eq:lower}
\boxed{\displaystyle
\Epk\ge \frac{K|\phi|}{16\pi m}.}
\end{equation}
No final vacuum-return hypothesis is required. In particular, a family whose principal phase stays a positive distance from zero must have \(m\Epk=\Omega(K)\).
\end{theorem}
\begin{proof}
Put \(q=\Epk/K\). Each prefix has
\(\sum_k|\beta_{j,k}|^2\le q\). For the next kick, take the quotient of its two adjacent prefix matrices. Equation~\eqref{eq:bog} and the triangle inequality give, with \(r^2=\sum_kx_k^2\),
\begin{equation}\label{eq:quotient}
\begin{aligned}
r&\le
\norm{\beta_{\rm new}}_2\sup_k|\alpha_{{\rm old},k}|
+\norm{\beta_{\rm old}}_2\sup_k|\alpha_{{\rm new},k}|\\
&\le2\sqrt{q(1+q)}.
\end{aligned}
\end{equation}
The previous prefix is denoted by \((\alpha_0,\beta_0)\). On one mode the ratio of the new to old diagonal coefficient is
\begin{equation}\label{eq:phase-ratio}
\frac{\alpha_{\rm new}}{\alpha_0}
=(1+\ii x)(1+z),\qquad
z=\frac{\ii x e^{2\ii\theta}\bar\beta_0}
 {(1+\ii x)\alpha_0}.
\end{equation}
Suppose first that \(q\le1/16\). Since
\[
|z|\le|x||\beta_0|
\le 2q\sqrt{1+q}<\frac12 ,
\]
the same bound holds throughout the ramp \(x\mapsto tx\). Both factors in \eqref{eq:phase-ratio} stay in the right half-plane. Their continuous argument increments consequently have no hidden winding.

Subtract the standalone generator mean \(x/2\) from half the argument increment and sum over modes. Using
\(|\arctan x-x|\le |x|^3/3\),
\(|\arg(1+z)|\le2|z|\), and Cauchy--Schwarz gives
\begin{equation}\label{eq:phase-step}
\left|\Delta\Phi-\frac12\sum_k x_k\right|
\le\frac{r^3}{6}+r\sqrt q\le4q .
\end{equation}
For the last inequality, substitute \eqref{eq:quotient}; the ratio of its right side to \(q\) is at most
\[
\begin{gathered}
2\sqrt{1+q}+\frac43\sqrt q(1+q)^{3/2}<4,\\
0<q\le1/16.
\end{gathered}
\]
The case \(q=0\) is immediate. Summing \eqref{eq:phase-step} and using balance gives \(|\phi|\le4mq\). If \(q>1/16\), the bound \(|\phi|\le\pi\) and \(m\ge1\) imply \(q\ge|\phi|/(16\pi m)\). Combining the two ranges proves \eqref{eq:lower}.
\end{proof}
The numerical constant is conservative. The sharpness claim below concerns the \(K/m\) order under the stated control and phase hypotheses, rather than optimization of this constant.

\section{A family that attains the order}\label{sec:construction}
Choose a positive integer \(K\) with nonempty one-polarization shell
\begin{equation}\label{eq:shell}
S_K=\{k:K\le k\le2K,\ k\equiv1\pmod8\},\qquad
L=|S_K|\asymp K,
\end{equation}
and fixed \(\lambda\in\R\setminus\{0\}\). For \(n\ge1\), set
\begin{equation}\label{eq:eta}
\eta=\frac{\lambda}{2s\sqrt{Ln}},\qquad
T_\theta=\exp\![\ii\eta\sum_{k\in S_K}X_{k,\theta}^2].
\end{equation}
Equivalently, the exponent is
\(\ii\lambda\sum_{k\in S_K} kQ_{k,\theta}^2/\sqrt{Ln}\).
The coefficients in this latter expression are common across values of \(s\); its \(s\)-dependence comes from the specified quadrature normalization.

Define the displayed operator word by
\begin{equation}\label{eq:word}
\begin{aligned}
C_\theta&=T_\theta T_{\theta+\pi/4}
               T_\theta^\dagger T_{\theta+\pi/4}^\dagger,\\
W&=C_0C_{\pi/2},\qquad V=W^n .
\end{aligned}
\end{equation}
Rightmost factors act first. Thus the first chronological pulse is
\(T_{3\pi/4}^\dagger\); all \(8n\) individual shears count toward \(m\).
The residue class in \eqref{eq:shell} allows common quadrature dials to be obtained from rotations generated by \(H_r\). We treat the pulse axes as specified controls; the model assigns no apparatus or rotation-time budget.

\begin{theorem}[Uniform attaining construction]\label{thm:upper}
Let \(s\) range over a compact subinterval of \((0,\infty)\) and keep \(\lambda\ne0\) fixed. For sufficiently large \(K\), uniformly over all integers \(n\ge1\), the balanced word \eqref{eq:word} obeys
\begin{equation}\label{eq:upper}
\begin{aligned}
\Epk&=\Theta(K/n),&
\Eout&=O(K^{-2}n^{-2}),\\
\norm{W^n\vac-e^{-2\ii\lambda^2/s^2}\vac}
&=O((Ln)^{-1/2}).
\end{aligned}
\end{equation}
The constants may depend on \(\lambda\) and that compact interval. Whenever the target principal phase stays away from zero modulo \(2\pi\), this family attains the \(K/m\) order in Theorem~\ref{thm:lower}.
\end{theorem}
\begin{proof}
All selected modes have the same \(2\times2\) matrix. Direct multiplication for one commutator gives
\begin{equation}\label{eq:comm-exp}
\alpha_C=1-8\ii\eta^2+O(\eta^4),\qquad
\beta_C=O(\eta^2).
\end{equation}
Rotating both axes by \(\pi/2\) leaves \(\alpha_C\) unchanged and replaces \(\beta_C\) by \(-\beta_C\). Consequently
\begin{equation}\label{eq:double}
\begin{aligned}
\beta_W&=\beta_C(\bar\alpha_C-\alpha_C)=O(\eta^4),\\
\alpha_W&=1-16\ii\eta^2+O(\eta^3).
\end{aligned}
\end{equation}
The lifted one-mode vacuum phase of \(W\) is therefore
\(-8\eta^2+O(\eta^3)\). All eight partial paths are \(I+O(\eta)\), so for sufficiently small \(\eta\) this lift is the branch connected to identity. The finite algebraic cancellation in the first line of \eqref{eq:double} is one of the supplied Lean statements; its order estimates and vacuum interpretation are analytic.

For two Bogoliubov matrices,
\[
|\beta_{12}|\le
|\beta_1|\sqrt{1+|\beta_2|^2}
+|\beta_2|\sqrt{1+|\beta_1|^2}.
\]
Thus \(\asinh|\beta|\) is subadditive. After \(r\le n\) full words, \(|\beta|=O(n|\eta|^4)\); adjoining any of the seven nontrivial partial words gives \(O(|\eta|+n|\eta|^4)=O(|\eta|)\). These estimates are uniform because \(n|\eta|^4=O(L^{-2}n^{-1})\) and \(n|\eta|^3=O(L^{-3/2}n^{-1/2})\). Summing \(k|\beta|^2\) yields
\begin{equation}\label{eq:cost-sum}
\Epk=O(KL\eta^2),\qquad
\Eout=O(KL n^2\eta^8).
\end{equation}
The first actual kick has \(|\beta|=2|\eta|\), so its occupation is \(4\eta^2\sum_{S_K}k=\Theta(K/n)\), proving the peak lower estimate.

To control phase composition, let \(\psi\in\R\) be the continuously lifted vacuum phase of \(W\) on the whole shell, obtained by summing the one-mode lifts along the specified pulses. It need not be the principal phase. The modulus of the vacuum overlap gives
\[
\norm{W\vac-e^{\ii\psi}\vac}=O(\sqrt L\,\eta^4),
\quad
\psi=-8L\eta^2+O(L|\eta|^3).
\]
A unitary telescope compares \(W^n\vac\) to \(e^{\ii n\psi}\vac\) with error \(O(n\sqrt L\,\eta^4)\). The phase error is \(O(nL|\eta|^3)\), while \(8nL\eta^2=2\lambda^2/s^2\). These are respectively \(O(L^{-3/2}n^{-1})\) and \(O((Ln)^{-1/2})\), proving the norm statement without replacing a continuous lift by a principal square root.
\end{proof}

The estimates distinguish several limits. Fixed \(n\) and \(K\to\infty\) give vanishing outgoing occupation and peak occupation of order \(K\). For growing \(n\), the peak tends to zero if \(n/K\to\infty\). With one fixed nonempty finite shell, the same calculation as \(n\to\infty\) gives peak \(O(n^{-1})\), outgoing \(O(n^{-2})\), and the same limiting vacuum phase; constants then depend on that shell. These are vacuum limits: scalar endpoint convergence on a general admitted subspace additionally requires the escaping-shell tail condition below. Increasing depth is an explicit resource trade, not a statement that operation time or source preparation is free.

Compact positive \(s\) and nonzero \(\lambda\) do not by themselves exclude phase wrapping. Sharpness as a \emph{phase} cost is asserted only on parameter choices for which
\(\operatorname{dist}(2\lambda^2/s^2,2\pi\mathbb Z)\) has a positive lower bound. The occupation estimates themselves need no such restriction.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{pulse_cost.pdf}
\caption{Finite-matrix checks of the construction at \(K=512\), \(s=2\), \(\lambda=1\), with \(L=64\). The peak occupation is evaluated after each of the \(8n\) actual kicks. The dotted curve is the exact first-kick load \(4\eta^2\sum_{S_K}k/K\); both curves have the proved \(n^{-1}\) order, without an optimal-constant claim. The lower curve is the bound \(|\phi|/(128\pi n)\) using the computed principal phase. The proof of the scaling is Theorem~\ref{thm:upper}. Data and code accompany the manuscript.}\label{fig:pulse}
\end{figure}

\section{Coherent endpoints and hard monitoring}\label{sec:monitor}
For the escaping-shell discussion, embed the finite controls in the countable-mode Fock space and take \(H_r\) to be the ambient nonnegative sum over all modes; optional spectators carry zero load. On the vacuum protocols its expectation agrees with the selected-shell sum. Let \(R_K\) be the projection onto the shell vacuum, acting as identity elsewhere. If \(P\) is any orthogonal projection and \(c=e^{-2\ii\lambda^2/s^2}\), the shell-only action gives
\begin{equation}\label{eq:endpoint}
\norm{(W^n-cI)P}
\le \norm{W^n\vac-c\vac}+2\norm{(1-R_K)P}.
\end{equation}
This follows by splitting \(P=R_KP+(1-R_K)P\). On \(R_K\HH\), the first norm is the shell vacuum norm, while \(\norm{W^n-cI}\le2\).

For a fixed finite-rank \(P\) in the chosen countable-mode Fock representation, \(R_K\to I\) strongly and hence \(\norm{(1-R_K)P}\to0\). Alternatively, for a possibly varying \(P_K\), a uniform quadratic-form bound
\[
\sup_{\substack{\psi\in P_K\HH\\\|\psi\|=1}}
\langle\psi,H_r\psi\rangle\le E_P
\]
implies \(\norm{(1-R_K)P_K}\le\sqrt{E_P/K}\). Thus \(E_P=o(K)\) suffices for coherent endpoint convergence, with no rank condition. In either case \(P_KW^nP_K\to cP_K\) and the outgoing rejected norm tends to zero.

\begin{theorem}[Exact hard monitor]\label{thm:monitor}
Let \(P=\one_{\{H_r\le B\}}\) with \(0\le B<K\), and insert \(P\) after every individual kick in \eqref{eq:word}. The successful, unnormalized operator on \(P\HH\) is
\begin{equation}\label{eq:monitor}
A_{K,n}P,\qquad
A_{K,n}=(1+4\eta^2)^{-2nL}>0.
\end{equation}
For the scaling \eqref{eq:eta}, as \(Ln\to\infty\),
\begin{equation}\label{eq:monitor-limit}
A_{K,n}\longrightarrow e^{-2\lambda^2/s^2},
\qquad
|A_{K,n}|^2\longrightarrow e^{-4\lambda^2/s^2}.
\end{equation}
There is no phase in this monitored word.
\end{theorem}
\begin{proof}
The inequality \(K>B\) implies \(P\le R_K\). For each shell pulse \(U\), \(PUP=aP\), where \(a\) is its shell vacuum overlap. Its modulus is \((1+4\eta^2)^{-L/4}\); its exact adjoint has conjugate overlap. Four conjugate pairs occur in each eight-kick word, giving \eqref{eq:monitor}. Taking logarithms and using \(4\eta^2=\lambda^2/(s^2Ln)\) proves \eqref{eq:monitor-limit}.
\end{proof}
The comparison is between unnormalized maps. At a single fixed \(s\), conditioning on success and renormalizing removes the attenuation from the surviving state; its success probability still records it. For coherent superpositions of different \(s\), the positive factors also change relative weights. A normalized successful state alone cannot establish the attenuation claim.

This scaling has finite accumulated quadratic loss despite increasingly weak individual kicks. It is consistent with the diffusive threshold in large-time Zeno limits~\cite[Thm.~1(ii), Eq.~(17)]{facchi}. Our exact product is specific to a fixed shell-vacuum monitor; it does not describe moving projections or identify a gravitational selection rule.

The tail requirement for a general repeated monitor is stronger than for an endpoint. Put \(\tau=\norm{(1-R_K)P_K}\). For one shell unitary \(U\) with vacuum overlap \(a\), a block decomposition relative to \(R_K\) gives
\begin{equation}\label{eq:monitor-tail}
\norm{P_KUP_K-aP_K}
\le2\tau\sqrt{1-|a|^2}+2\tau^2.
\end{equation}
The two off-diagonal blocks have norm \(\sqrt{1-|a|^2}\). Telescoping the \(8n\) contractions, with \(1-|a|^2=O(n^{-1})\), bounds the error from the scalar product by
\(O(\sqrt n\,\tau+n\tau^2)\).
Thus \(n\tau^2\to0\) is a sufficient tail condition. With a fixed \(H_r\)-form bound it follows from \(n=o(K)\), which does not cover the peak-vanishing regime \(n/K\to\infty\) of Theorem~\ref{thm:upper}. This estimate is not a necessity theorem. The exact hard monitor remains valid in that regime; this estimate does not establish the same conclusion for a general \(P_K\) from the stated first-moment bound alone.

\section{Pair response and rejected amplitudes}\label{sec:response}
Fix \(L\ge1\) modes and \(s>0\). In this section \(P\) is a nonzero finite-rank orthogonal \emph{admitted} projection, \(d=\operatorname{rank}P\), and \(Q=I-P\) within the same sector. Write
\(\tp(T)=d^{-1}\Tr_{P\HH}(T)\). This is the uniform ensemble on \(P\HH\); it is not the expectation in an arbitrary nonuniform density matrix on that subspace.

Define the pair raiser and its two self-adjoint quadratures by
\begin{equation}\label{eq:pair}
C=\frac1{s\sqrt L}\sum_{k=1}^L(a_k^\dagger)^2,\qquad
X=C+C^\dagger,\qquad Y=\ii(C-C^\dagger).
\end{equation}
Assume \(\operatorname{Ran}P\subset\Dom N\) for the unbounded oscillator sources. The finite-shell quadratic ladder maps are bounded in the graph norm of \(N\), so all maps from \(P\HH\) below are defined. Commutators are forms on \(P\HH\):
\[
P[X,Y]P:=(XP)^*YP-(YP)^*XP .
\]
No hypothesis that \(XY\) or \(YX\) is an operator on \(\operatorname{Ran}P\) is made.

\begin{proposition}[Tracial pair response]\label{prop:response}
With the preceding hypotheses, put
\begin{equation}\label{eq:chi}
\begin{aligned}
u_\uparrow&=d^{-1}\norm{QCP}_{\HS}^2,&
u_\downarrow&=d^{-1}\norm{QC^\dagger P}_{\HS}^2,\\
\chi&=(2\ii)^{-1}\tp(P[X,Y]P).
\end{aligned}
\end{equation}
Then
\begin{equation}\label{eq:sumrule}
\chi=u_\uparrow-u_\downarrow
=\frac2{s^2}+\frac4{s^2L}\tp(PNP).
\end{equation}
For \(L_X=d^{-1}\|QXP\|_{\HS}^2\) and \(L_Y=d^{-1}\|QYP\|_{\HS}^2\),
\begin{equation}\label{eq:survival}
L_X+L_Y=2(u_\uparrow+u_\downarrow)\ge2\chi,
\qquad |\chi|\le\sqrt{L_XL_Y}.
\end{equation}
\end{proposition}
\begin{proof}
The sign convention gives \([X,Y]=2\ii[C^\dagger,C]\). Insert \(P+Q\) between the ladder factors. The internal Hilbert--Schmidt squares cancel in trace because \(PC^\dagger P=(PCP)^*\). On the finite-particle core,
\[
[C^\dagger,C]=\frac1{s^2L}\sum_k(4n_k+2).
\]
Graph-norm approximation extends the equality to the stated forms. The parallelogram identity gives the first equality in \eqref{eq:survival}; Cauchy--Schwarz applied to the imaginary rejected Gram element gives the last inequality.
\end{proof}
Shell-vacuum admitted states attain both lower constraints, including the spectator multiplicity. Equality is not asserted for arbitrary \(P\). If \(U(t)\) is a strongly continuous unitary family differentiable on \(P\HH\) at zero with first derivative \(\ii X\), then
\[
\tp(PU(t)^*QU(t)P)=t^2L_X+o(t^2).
\]
Finite rank makes the finitely many vector limits sufficient. Real survival coefficients constrain the possible magnitude of \(\chi\), but do not identify its sign or value: replacing \(Y\) by \(-Y\) preserves both and reverses the response. Closure of both specified first jets, \(QXP=QYP=0\), forces this tracial response to vanish. It does not force every internal matrix element to vanish.

The complement identity itself is established algebra. Tran et al.\ express circular-drive depletion with complementary projectors~\cite[Eqs.~(15)--(17)]{tran}, and Bianco and Resta explain finite trace cancellation~\cite[Eqs.~(6)--(7)]{bianco}. Here the particular source and regulator determine the positive oscillator value and its possible finite-cutoff defect.

\subsection{A domain-safe endpoint experiment}
\begin{proposition}[Two-history first-jet limit]\label{prop:jets}
Let \(U(x)\) and \(V(y)\) be strongly continuous unitary families with \(U(0)=V(0)=I\), differentiable at zero on \(P\HH\) with first jets \(\ii X,\ii Y\). Under the form convention above,
\begin{equation}\label{eq:histories}
\lim_{\substack{x,y\to0\\xy\ne0}}
\frac{\tp(P[U(x)V(y)-V(y)U(x)]P)}{xy}
=-2\ii\chi .
\end{equation}
\end{proposition}
\begin{proof}
The numerator is the trace of
\([(U-I),(V-I)]\). In each matrix element move the left factor to the bra and differentiate the two resulting vectors separately. Adjoint derivatives have opposite signs because
\(U^*-I=-U^*(U-I)\) and the families are strongly continuous. Summing over a finite orthonormal basis of \(P\HH\) yields the form \(-P[X,Y]P\). No derivative on an already excited vector is needed.
\end{proof}
For bounded, norm-differentiable jets, the four-leg word \(U(x)V(y)U(x)^*V(y)^*\) also has mixed coefficient \(-[X,Y]\). That assertion for arbitrary unbounded families needs additional product-domain or limit control; Proposition~\ref{prop:jets} avoids it. In the exact quadratic normalization of \eqref{eq:word}, the sum of the two rotated commutators has half the \(X,Y\) response, namely \(-\ii\chi\).

Common continuous rephasings of the separate source families cancel from \eqref{eq:histories} in the limit. Pure higher single-source jets do not enter it. Independent history-level phases, altered first jets, and independently chosen mixed deformations are not covered. Experimentally, \eqref{eq:histories} requires calibrated complex amplitudes for two histories.

For a transfer test, compare rejected maps on the same admitted space with isometrically matched rejected spaces. If the normalized Hilbert--Schmidt errors in the raising and lowering maps are \(\epsilon_\pm\), and the reference norms are \(b_\pm\), then
\begin{equation}\label{eq:transfer}
|\chi_{\rm phys}-\chi_{\rm ref}|
\le\sum_{\sigma=\pm}(2b_\sigma\epsilon_\sigma+\epsilon_\sigma^2).
\end{equation}
This is the difference-of-squared-norms inequality. If the sources change sector, other-sector leakage must be separated: its raising-minus-lowering difference is signed and can mimic the same-sector response.

\section{What sharp number cutoffs remove}\label{sec:cutoff}
\subsection{Tensor and total-number regulators}
For a single oscillator compressed to levels \(0,\ldots,M\), let \(a_M\) be the finite lowering matrix. Direct action on a number vector gives
\begin{equation}\label{eq:tensor}
[a_M^2,(a_M^\dagger)^2]
=4n+2-(n+1)(n+2)\one_{\{n\ge M-1\}}.
\end{equation}
The indicator is interpreted literally for the trivial cutoffs as well. In a tensor product of such regulators, the correction is the sum of the separate positive removed weights. The normalized trace over the full finite regulator is zero by cyclicity, regardless of the intended physical interpretation.

A total-number ceiling is different. Write
\(\Pi_M=\one_{\{N\le M\}}\), \(M\ge2\), and
\(C_M=\Pi_M C\Pi_M\). Since \(C^\dagger\) lowers \(N\) by two,
\begin{equation}\label{eq:cutoff}
\begin{aligned}
\relax[C_M^\dagger,C_M]
={}&\Pi_M\left(\frac2{s^2}+\frac{4N}{s^2L}\right)\Pi_M\\
&-\Pi_M C^\dagger(1-\Pi_M)C\Pi_M .
\end{aligned}
\end{equation}
The removed form is positive and is supported on \(N=M-1,M\). At either of these levels it is the full coherent raising norm \(C^\dagger C\), including interference between different pair-creation paths.

Equation~\eqref{eq:cutoff} is obtained by inserting \(\Pi_M+(1-\Pi_M)\) into both products. The possible lowering defect vanishes because
\((1-\Pi_M)C^\dagger\Pi_M=0\).
This is precisely the hypothesis needed for the ring identity in the Lean companion. It is a condition on the \emph{regulator} \(\Pi_M\), not a condition imposed on an arbitrary admitted \(P\le\Pi_M\). The resulting operator identity can then be traced against such a \(P\), without assuming \([P,N]=0\).

For a ceiling in \(H_r\), the same removed-raising form is valid because lowering also decreases \(H_r\). Its boundary is mode dependent, so the following total-\(N\) diagonalization cannot be used for its defect.

\subsection{The collective ladder and its correction}
Set \(B^\dagger=\frac12\sum_k(a_k^\dagger)^2\), so that
\([B,B^\dagger]=N+L/2\) and \(C=2B^\dagger/(s\sqrt L)\).
In the Bargmann representation, let \(h\) be a homogeneous harmonic polynomial of degree \(\ell\), \(Bh=0\), with any multiplicity label. The normalized vectors generated by \((B^\dagger)^j h\) form ladders at number \(N=\ell+2j\), with squared weights
\begin{equation}\label{eq:weights}
\begin{aligned}
w_{\ell,j}&=\frac4{s^2L}(j+1)(j+\ell+L/2),\\
v_{\ell,j}&=\frac4{s^2L}j(j+\ell+L/2-1),\\
w_{\ell,j}-v_{\ell,j}
&=\frac2{s^2}+\frac{4(\ell+2j)}{s^2L}.
\end{aligned}
\end{equation}
At \(j=0\), \(v_{\ell,0}=0\); at \(j\ge1\), it equals \(w_{\ell,j-1}\).

For completeness, the finite-dimensional degree-\(n\) polynomial space splits orthogonally as \(\ker B\oplus\operatorname{Ran}B^\dagger\), the range being taken from degree \(n-2\). Iterating gives the harmonic ladders. The commutator yields
\[
B(B^\dagger)^{j+1}h
=(j+1)(j+\ell+L/2)(B^\dagger)^j h,
\]
which gives their norm recursion and \eqref{eq:weights}. Orthogonality follows by moving lowering powers to the opposite side; the lowest-weight (harmonic) multiplicities may be chosen orthonormally. This analytic identification is standard collective-boson algebra~\cite[Supplement, Eqs.~(S34)--(S36), Sec.~VI.A]{roberts}; it is not part of the supplied Lean proof.

At fixed total number \(n\), put
\(f(j)=(j+1)(n-j+L/2)\), \(0\le j\le\lfloor n/2\rfloor\). The corrected forward increment is
\begin{equation}\label{eq:increment}
f(j+1)-f(j)=n+L/2-2j-2\ge L/2
\end{equation}
for \(j<\lfloor n/2\rfloor\). The \(-2\) is essential. The maximum is still at the last allowed \(j\), giving
\begin{equation}\label{eq:degree-bound}
\begin{aligned}
w_{\ell,j}&\le
\frac4{s^2L}(\lfloor n/2\rfloor+1)(\lceil n/2\rceil+L/2)\\
&\le\frac{(n+2)(n+L+1)}{s^2L}.
\end{aligned}
\end{equation}
For even \(n\), the sharper numerator is \((n+2)(n+L)\); for odd \(n\), it is \((n+1)(n+L+1)\). The direct polynomial estimate in \eqref{eq:increment} yields the conservative bound used below. This estimate is also checked in Lean.

\subsection{Coherent and small-mean counterexamples}
With \(L=M=2\), consider
\[
\psi_\pm=(|20\rangle\pm|02\rangle)/\sqrt2 .
\]
Their full number-basis probabilities, and hence both one-mode occupation laws, coincide. Yet
\begin{equation}\label{eq:coherent-witness}
\langle\psi_+,[C_M^\dagger,C_M]\psi_+\rangle=-2/s^2,
\quad
\langle\psi_-,[C_M^\dagger,C_M]\psi_-\rangle=0.
\end{equation}
Both uncut responses are \(6/s^2\), while the removed raising norms are \(8/s^2\) and \(6/s^2\). Indeed \(C_M\psi_\pm=0\), and \(C_M^\dagger\psi_+=\sqrt2\,|00\rangle/s\), \(C_M^\dagger\psi_-=0\). The two states occupy different collective ladders, \((\ell,j)=(0,1)\) and \((2,0)\). Thus probabilities in that ladder basis are not the separate-mode statistics.

The supplied finite formal witness uses the real invariant span
\(\{|00\rangle,|20\rangle,|02\rangle\}\), on which
\[
A_s=\begin{pmatrix}0&0&0\\1/s&0&0\\1/s&0&0\end{pmatrix},
\qquad v_\pm=\frac1{\sqrt2}(0,1,\pm1)^{\mathsf T}.
\]
It proves unit norms, identical squared coordinates, and
\(\norm{A_sv_+}^2-\norm{A_s^{\mathsf T}v_+}^2=-2/s^2\),
with zero for \(v_-\). Identifying \(A_s\) with the restriction of \(C_M\) gives \eqref{eq:coherent-witness} analytically. It is this real three-state calculation, rather than a formal Fock construction, that is checked in Lean.

\begin{proposition}[Failure of a first moment for a sharp probe]\label{prop:negative}
For one mode and integer \(t\ge2\), choose
\[
M=t^4,\qquad p=t^{-6},\qquad
\psi_t=\sqrt{1-p}\,|0\rangle+\sqrt p\,|M\rangle .
\]
Then \(\psi_t\to\vac\) in norm and \(\langle N\rangle=t^{-2}\to0\), but
\begin{equation}\label{eq:negative}
\begin{aligned}
\chi_M&=\frac{2(1-p)-pM(M-1)}{s^2}\\
&=\frac{2-2t^{-6}-t^2+t^{-2}}{s^2}
\le\frac{3-t^2}{s^2}\longrightarrow-\infty .
\end{aligned}
\end{equation}
The uncut response tends to \(2/s^2\).
\end{proposition}
The diagonal control
\(\rho_t=(1-p)|0\rangle\langle0|+p|M\rangle\langle M|\)
has the same mean and the same response \eqref{eq:negative}, since this one-mode commutator is number diagonal. Coherence is therefore unnecessary for the small-mean pathology, unlike the interference in \eqref{eq:coherent-witness}. This nonuniform mixture is not the normalized trace of its rank-two support. The pure state in Proposition~\ref{prop:negative} gives the required rank-one admitted projection \(P_t=|\psi_t\rangle\langle\psi_t|\).

This is a cutoff-dependent state sequence. It does not contradict graph-norm approximation of a fixed finite-rank frame in \(\Dom N\). For such a fixed frame, cutoff and reorthonormalization preserve the quadratic forms in the limit. For varying frames, an appropriate uniform square-number-tail estimate, or direct control of the removed map in \eqref{eq:cutoff}, is needed. Merely observing norm convergence and a small mean occupation is insufficient.

\section{A bounded probe and a finite-cutoff floor}\label{sec:cap}
The preceding failure concerns the untreated quadratic probe at a sharp ceiling. Define instead a bounded pair raiser
\begin{equation}\label{eq:capdef}
C_b=Cf_b(C^\dagger C),\qquad
f_b(u)=\sqrt{\frac{\min(u,b)}u}\quad(u>0),
\end{equation}
with \(b>0\) and \(f_b(0)=1\). This formula denotes the bounded closure: on each collective ladder it replaces \(w_{\ell,j}\) by \(\min(w_{\ell,j},b)\). Thus \(\|C_b\|\le\sqrt b\), and \(X_b=C_b+C_b^\dagger\), \(Y_b=\ii(C_b-C_b^\dagger)\) are bounded self-adjoint sources. The capped raiser still increases \(N\) by exactly two, so \((1-\Pi_M)C_b^\dagger\Pi_M=0\).

The commutator \(\Delta_b=[C_b^\dagger,C_b]\) is diagonal with eigenvalue
\begin{equation}\label{eq:delta}
\min(w_{\ell,j},b)-\min(w_{\ell,j-1},b)\ge0,
\end{equation}
where \(w_{\ell,-1}=0\). For each ladder vector the value is nondecreasing in \(b\) and tends to \((2+4N/L)/s^2\). In the uncut sector these capped responses converge monotonically to the normalized trace of the positive occupation form, with \(+\infty\) allowed. If \(\operatorname{Ran}P\subset\Dom N\), this limit agrees with the ideal first-jet trace in Section~\ref{sec:response}. The form limit does not subtract infinite transition strengths. Nonnegativity of the self-commutator of a bounded shift with nondecreasing weights is classical~\cite[Thm.~2]{stampfli}; the useful quantitative statement here concerns an additional finite ceiling.

\begin{theorem}[Capped response under one number moment]\label{thm:cap}
Let \(s>0\), integers \(L\ge1\), \(J\ge0\), \(M\ge J+2\), and
\begin{equation}\label{eq:capchoice}
b=\frac{(J+2)(J+L+1)}{s^2L}.
\end{equation}
Let \(P\) be a nonzero finite-rank orthogonal projection with \(P\le\Pi_M\) and \(\tp(PNP)\le B_0\). Set
\(C_{b,M}=\Pi_M C_b\Pi_M\) and
\(\chi_{b,M}=\tp(P[C_{b,M}^\dagger,C_{b,M}]P)\).
Then, without a commutation assumption on \(P\) and \(N\),
\begin{equation}\label{eq:capbound}
\boxed{\displaystyle
\chi_{b,M}\ge
\frac2{s^2}(1-\tfrac{B_0}{J+1})
-\frac{bB_0}{M-1}.}
\end{equation}
\end{theorem}
\begin{proof}
By \eqref{eq:degree-bound}, upward and downward weights at \(N\le J\) are unsaturated, so
\[
\Delta_b\ge(2/s^2)\one_{\{N\le J\}} .
\]
Outside that subspace \(\Delta_b\ge0\). The compression identity gives
\[
[C_{b,M}^\dagger,C_{b,M}]
=\Pi_M\Delta_b\Pi_M-D_{b,M},
\]
where \(D_{b,M}=\Pi_M C_b^\dagger(1-\Pi_M)C_b\Pi_M\).
This lost operator satisfies
\[
0\le D_{b,M}\le b\,\one_{\{M-1\le N\le M\}} .
\]
Both comparisons are operator inequalities before taking trace. Since
\(\one_{\{N\ge J+1\}}\le N/(J+1)\) and
\(\one_{\{N\ge M-1\}}\le N/(M-1)\), tracing against \(P/d\) proves \eqref{eq:capbound}.
\end{proof}
The lower bound certifies positivity only when its displayed right side is positive. For fixed \(B_0\), compact positive \(s\), and arbitrary \(L\ge1\), it gives
\[
\chi_{b,M}\ge 2/s^2-O(J^{-1}+J^2/M).
\]
Consequently \(J\to\infty\), \(J^2/M\to0\) preserves the vacuum floor in the limit; \(J\) of order \(M^{1/3}\) balances these sufficient error terms. The claim is a lower floor. It is not uniform recovery of the full excited contribution \(4\tp(N)/(s^2L)\) over all cutoff-dependent states with the same first-moment bound.

For an admitted orthonormal frame \(u_q\), \(1\le q\le d\), its ladder-coordinate weights
\begin{equation}\label{eq:frame}
p_a=\frac1d\sum_{q=1}^d |u_q(a)|^2
\end{equation}
are nonnegative and sum to one. Every diagonal response above is the corresponding weighted sum, even when \(P\) has coherences. The Lean frame theorem checks the finite scalar inequality for any nonempty family of unit-norm columns. Identifying \eqref{eq:frame} with the normalized trace of a projection additionally uses the orthonormal-frame interpretation given here.

The cap changes the probe. It does not construct or repair a gravitational clock, establish geometric admissibility of the nonlinear functional calculus in \eqref{eq:capdef}, or preserve the untreated finite-strength phase. Number truncation of dynamics is a related but different problem. Tong et al.\ obtain evolution-error estimates under specific bounded-step and sublinear growth hypotheses; their discussion explicitly separates isolated quadratic \(X^2\) or \(P^2\) terms, with growth exponent \(r=1\), from their \(r<1\) hypothesis class~\cite[Eqs.~(6a)--(6c), App.~A]{tong}. Their theorem is not used to infer our sharp-cutoff sign or its recovery.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{cutoff_response.pdf}
\caption{The sharp-cutoff failure and bounded-probe comparison for one mode, \(s=1.7\), \(p_M=M^{-3/2}\), and \(J=6\). Both use the same vacuum/top-level state at each \(M\). The capped curve and its certified lower bound use \(b=64/s^2\) and the uniform budget \(B_0=1\). The gray line is \(2/s^2\). Values are direct evaluations of the displayed formulas, not a clock simulation. The rational subfamily \(M=t^4\) is Proposition~\ref{prop:negative}.}\label{fig:cutoff}
\end{figure}

\begin{table*}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.16\textwidth}Xp{0.36\textwidth}@{}}
\toprule
Module & Exact kind of checked statement & Analytic or physical identification still required\\
\midrule
\code{Compression} &
Ring compression identity under \(P^2=P\) and \((1-P)DP=0\). &
Adjoints, positivity and identification of \(P\) with a lowering-invariant regulator. No Hilbert--Schmidt trace theorem.\\
\code{PairLadder} &
Specified scalar weights, their difference and degree bound, exact edge subtraction, and capped finite probability bound. &
Bargmann/Fock identification, actual spectral cutoff and infinite limiting statements.\\
\code{Frame} &
Nonnegative normalized coordinate weights for a finite nonempty family of unit columns; the same capped inequality. &
An orthonormal frame identifies a projection trace. No actual clock supplies a frame in Lean.\\
\code{Witness} &
Explicit \(3\times3\) real matrix and coherent vectors; rational-family scalar probability, mean and negative bound. &
Fock identification and norm-convergence and limiting consequences.\\
\code{Word} &
Off-diagonal pair-composition identity; rearrangement of eight conjugate complex scalar factors. &
Shear identification, order estimates, vacuum overlap and phase lift, peak theorem and monitor limit.\\
\bottomrule
\end{tabularx}
\caption{Formal coverage is the displayed finite algebra, with exact hypotheses. It does not cover the analytic peak law, operator domains, the tracial response theorem, infinite limits or gravitational transfer.}\label{tab:formal}
\end{table*}

\section{Physical normalization and limits of transfer}\label{sec:physical}
Chandrasekaran's chosen Gaussian radial example has variance \((2sk)^{-1}\) and a mode rotation in Eq.~(4.32), with \(s=A/(4G\hbar)\)~\cite{chandrasekaran}. At fixed \(s>0\), its connected amplitude in Eq.~(4.33) sums
\[
\frac1{2s^2}\sum_{k=1}^{N_{\rm rad}}
\frac{e^{-2\ii k/s}}{k^2}
\ \longrightarrow\ \frac{\operatorname{Li}_2(e^{-2\ii/s})}{2s^2}.
\]
Expanding at fixed radial cutoff first gives the cubic term
\(-\ii s^{-3}\sum_{k=1}^{N_{\rm rad}}k^{-1}\) in Eq.~(4.34), which diverges when that cutoff is removed. Here \(K\) is instead the lower edge of a controlled shell, and \(n\) counts repeated words. Our compact-positive-\(s\) estimates neither compute that two-insertion amplitude nor give a uniform small-\(G\), \(s\to\infty\) limit. The projection rule following Eq.~(5.20) acts after the last insertion, so replacing it by the monitor in Theorem~\ref{thm:monitor} changes the experiment.

There is a limited reduced-chart interpretation of the pair algebra. Freeze edge and normal data at a shear-free background, fix the angular registry and normalized angular profile, and prescribe a finite Galerkin block. The radiative symplectic normalization from Appendix A, Eq.~(A.20), becomes~\cite[Eq.~(A.20)]{chandrasekaran}
\begin{equation}\label{eq:reduced}
\frac{\Omega_s(h,g)}{\hbar}
=\frac{s}{4\pi}\int[(vh)'(vg)-(vg)'(vh)]\,dv .
\end{equation}
For smooth real packets \(f_k\) with disjoint compact supports inside the \(v\)-interval and with
\(\int f_k=0\) and \(\int|f'_k|^2=2\pi k^2\), put
\(g_k=-f'_k/k\). The integral for \(h=f_k/v\), \(g=g_k/v\) is
\[
\frac1k\int(f_kf_k''-(f_k')^2)\,dv=-4\pi k.
\]
Thus this prescribed block has \(\Omega_s=-\hbar sk\) on each packet pair and CCR quantization \([x_k,y_j]=\ii\delta_{kj}/(sk)\). This calculation is an analytic specialization of the stated reduced form. Here \(k\) is a packet normalization label, not an established frequency eigenvalue. It does not transport the cheap common radial dial or \(H_r\) resource theorem to general geometric packets.

A common reduced symbol
\(L^{-1/2}\sum_k k(\cos\theta\,x_k+\sin\theta\,y_k)^2\)
can be specified in that frozen finite chart. An actual gravitational source must separately justify its action, first-jet gain, dressing and embedding variation on the same admitted space. Algebraic membership, a matching symbol in two independently frozen charts, or a narrow-envelope limit at one fixed regulator does not establish that identification.

For an area-conditioned ensemble, the proposed density in Eqs.~(5.39)--(5.40) motivates a uniform trace only if its nonzero area block exists. The conditional nonzero cross-area block in Eq.~(5.41) does not by itself provide the chosen pair of oscillator sectors or a calibrated common reference~\cite{chandrasekaran}. If \(\operatorname{rank}P=0\), the normalized response is undefined. It is not a zero measurement.

The tagged preprint \emph{Ultraviolet obstructions to gravitational clocks in null-cone quantum gravity} gives a more concrete obstruction~\cite[Sec.~2.5, Thm.~B, Cor.~5.2]{uv_obstruction}. In its pinned one-polarization round-corner linearization and chosen positive-frequency Fock realization, the extended Weyl-ordered clock \emph{form} excludes every fixed finite normalized reading window as \(R\to\infty\), at fixed positive patch area \(s_p\). Here \(R\) denotes that preprint's full radial cutoff, called \(K\) there; it is not our shell lower edge \(K\). The chosen representation is not established to be Chandrasekaran's, and \(s_p\) needs a geometric relation to our \(s\). The form bound is not an existence theorem for a self-adjoint clock. Its nonlinear extension is conditional on an additional quantum commutator hypothesis~\cite[Secs.~8, 10--11]{uv_obstruction}. Capping our pair probe does not address that clock obstruction or establish a nonzero physical admitted space.

Across area sectors a scalar limit \(c_jP_j\) could be tested through a calibrated nonzero reference block \(B_{ij}\), since
\(P_iV_i^*P_i B_{ij}P_jV_jP_j\to\bar c_i c_j B_{ij}\).
Availability of \(B_{ij}\), its coherent readout and its relation to the source must be established. Even at one fixed area, a scalar endpoint phase needs a calibrated coherent comparison with a reference history; a vacuum population measurement alone cannot read it. Source gains also matter: multiplying both pair-source first jets \(X,Y\) by \(s\) removes the nominal \(s^{-2}\) vacuum response. An unconstrained word-dependent relative boost can mimic a two-area phase. Extensions to several areas or other representations require their own reference and nuisance assumptions.

The concrete transfer target is consequently a nonzero admitted rule, an area-neutral calibrated bounded source pair, and a matched rejected Gram matrix to which \eqref{eq:transfer} applies. A nonlinear four-dimensional interpretation remains conditional on those data.

\section{Formal scope and reproducibility}\label{sec:formal}
The Lean companion contains five scientific modules, one aggregate module and a separate audit. Table~\ref{tab:formal} summarizes its thirteen named theorem declarations.

For the capped finite sum, the exact interface retains \(s>0\), \(L\ge1\), \(J+2\le M\), levels \(\ell_a+2j_a\le M\), nonnegative weights summing to one, and their first-moment bound. The frame version assumes finitely many coordinates and a nonempty finite family of unit columns. Mutual orthogonality and identification with a projection trace are additional analytic inputs. The ring theorem requires both idempotence and no lowering leakage; it is applied to the regulator \(\Pi_M\). Neither formal word identity assumes the oscillator shear formula or proves a Gaussian vacuum phase.

The supplied evidence records two producer verification runs using Lean 4.36.0 and Mathlib commit
\code{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.
Each run records seven successful compiles including the audit, thirteen named axiom checks and five kernel replays. The runs produced identical source hashes, named axiom output and compiled-module hashes. A subsequent source audit matched all seven Lean files and checked the saved compilation and kernel log hashes. Compilation evidence comes from the recorded producer runs.

The numerical figures evaluate finite matrix or scalar formulas. Appendix~\ref{app:word} fixes the multiplication convention used to generate them.

\section*{Contributions and status}
Mark Gladden initiated and directed the research, selected its scope and commissioned the manuscript and reviews. AI systems contributed to mathematical development, literature comparison, proof code, critical review, drafting, calculations and checks. The manuscript received independent AI-assisted assessment. The Lean verification described above is limited to the finite statements in Table~\ref{tab:formal}. No independent human verification or external peer review is claimed.

\appendix
\section{Word order and a sign check}\label{app:word}
For one mode let \(M_\theta(\eta)\) have upper row
\((1+2\ii\eta,2\ii\eta e^{2\ii\theta})\). Matrix multiplication in the displayed order of \(C_0\) gives
\begin{equation}\label{eq:exact-C}
\begin{aligned}
\alpha_C={}&1-8\ii\eta^2+(32+32\ii)\eta^4,\\
\beta_C={}&(8-8\ii)\eta^2+(16+16\ii)\eta^3\\
&+(-32+32\ii)\eta^4.
\end{aligned}
\end{equation}
These explicit polynomials make the phase sign and cancellation in \eqref{eq:double} directly checkable. They are analytic matrix algebra; the supplied formal word theorem assumes abstract complex coefficients \(a,b\) and proves the composition identity.

The eight chronological pulses in each cycle, written as angle and sign of \(\eta\), are
\[
(3\pi/4,-),\ (\pi/2,-),\ (3\pi/4,+),\ (\pi/2,+),
\]
\[
(\pi/4,-),\ (0,-),\ (\pi/4,+),\ (0,+).
\]
Starting from \(M=I\), the next physical prefix is obtained by left multiplication with the next matrix. The occupation is \(\sum_{S_K}k|\beta|^2\). For phase tracking, the numerical code adds the small argument increments of the diagonal coefficient rather than applying a principal square root to the product.

At \(s=2,\lambda=1,K=8192,n=512\), the direct finite calculation gives, to the displayed precision, vacuum phase \(-0.499999762\), \(n\Epk/K\approx0.750853\), and \(K^2n^2\Eout\approx383.91\). The exact monitored survival probability is approximately \(0.367879529\). These values are checks of the stated convention and formulas, with no implication of an experiment or a physical clock simulation.

\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{12}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Childs and Wiebe(2013)]{childs_wiebe}
Andrew~M. Childs and Nathan Wiebe.
\newblock Product formulas for exponentials of commutators.
\newblock \emph{Journal of Mathematical Physics}, 54\penalty0 (6):\penalty0
  062202, 2013.
\newblock \doi{10.1063/1.4811386}.
\newblock URL \url{https://arxiv.org/abs/1211.4945v2}.
\newblock arXiv version 2 consulted, 7 February 2013.

\bibitem[Chen et~al.(2022)Chen, Childs, Hafezi, Jiang, Kim, and Xu]{chen}
Yu-An Chen, Andrew~M. Childs, Mohammad Hafezi, Zhang Jiang, Hwanmun Kim, and
  Yijia Xu.
\newblock Efficient product formulas for commutators and applications to
  quantum simulation.
\newblock \emph{Physical Review Research}, 4\penalty0 (1):\penalty0 013191,
  2022.
\newblock \doi{10.1103/PhysRevResearch.4.013191}.
\newblock URL \url{https://arxiv.org/abs/2111.12177v1}.
\newblock arXiv version 1 consulted, 23 November 2021.

\bibitem[Fuentes~Aguilar(2026)]{fuentes}
Jes{\'u}s Fuentes~Aguilar.
\newblock Quantum sensing with a driven oscillator that returns to the vacuum.
\newblock \emph{Discover Quantum Science}, 2:\penalty0 44, 2026.
\newblock \doi{10.1007/s44464-026-00048-2}.
\newblock URL
  \url{https://link.springer.com/article/10.1007/s44464-026-00048-2}.
\newblock Published 26 October 2026.

\bibitem[Tran et~al.(2017)Tran, Dauphin, Grushin, Zoller, and Goldman]{tran}
D.~T. Tran, A.~Dauphin, A.~G. Grushin, P.~Zoller, and N.~Goldman.
\newblock Probing topology by ``heating'': Quantized circular dichroism in
  ultracold atoms.
\newblock \emph{Science Advances}, 3:\penalty0 e1701207, 2017.
\newblock \doi{10.1126/sciadv.1701207}.
\newblock URL \url{https://arxiv.org/abs/1704.01990v2}.
\newblock arXiv version 2 consulted, 16 July 2017.

\bibitem[Bianco and Resta(2011)]{bianco}
Raffaello Bianco and Raffaele Resta.
\newblock Mapping topological order in coordinate space.
\newblock \emph{Physical Review B}, 84:\penalty0 241106(R), 2011.
\newblock \doi{10.1103/PhysRevB.84.241106}.
\newblock URL \url{https://arxiv.org/abs/1111.5697v3}.
\newblock arXiv version 3 consulted, 20 January 2012.

\bibitem[Derezi{\'n}ski(2017)]{derezinski}
Jan Derezi{\'n}ski.
\newblock Bosonic quadratic {Hamiltonians}.
\newblock \emph{Journal of Mathematical Physics}, 58\penalty0 (12):\penalty0
  121101, 2017.
\newblock \doi{10.1063/1.5017931}.
\newblock URL \url{https://users.fuw.edu.pl/~derezins/diagonal-published.pdf}.
\newblock Published version consulted, 26 December 2017.

\bibitem[Facchi and Ligab{\`o}(2017)]{facchi}
Paolo Facchi and Marilena Ligab{\`o}.
\newblock Large-time limit of the quantum {Zeno} effect.
\newblock \emph{Journal of Mathematical Physics}, 58\penalty0 (3):\penalty0
  032103, 2017.
\newblock \doi{10.1063/1.4978851}.
\newblock URL \url{https://home.ba.infn.it/~facchi/papers/146%20Zenolimit.pdf}.
\newblock Published version consulted.

\bibitem[Roberts and Clerk(2023)]{roberts}
David Roberts and A.~A. Clerk.
\newblock Competition between two-photon driving, dissipation, and interactions
  in bosonic lattice models: An exact solution.
\newblock \emph{Physical Review Letters}, 130:\penalty0 063601, 2023.
\newblock \doi{10.1103/PhysRevLett.130.063601}.
\newblock URL
  \url{https://journals.aps.org/prl/abstract/10.1103/PhysRevLett.130.063601}.
\newblock Supplemental Material, supplemental\_UPDATED2.pdf, dated 9 January
  2023, Eqs. (S34)--(S36) and Sec. VI.A.

\bibitem[Stampfli(1966)]{stampfli}
Joseph~G. Stampfli.
\newblock Which weighted shifts are subnormal.
\newblock \emph{Pacific Journal of Mathematics}, 17\penalty0 (2):\penalty0
  367--379, 1966.
\newblock URL \url{https://msp.org/pjm/1966/17-2/pjm-v17-n2-p16-p.pdf}.

\bibitem[Tong et~al.(2022)Tong, Albert, McClean, Preskill, and Su]{tong}
Yu~Tong, Victor~V. Albert, Jarrod~R. McClean, John Preskill, and Yuan Su.
\newblock Provably accurate simulation of gauge theories and bosonic systems.
\newblock \emph{Quantum}, 6:\penalty0 816, 2022.
\newblock \doi{10.22331/q-2022-09-22-816}.
\newblock URL \url{https://arxiv.org/abs/2110.06942v2}.
\newblock arXiv version 2 consulted, 20 September 2022.

\bibitem[Chandrasekaran(2026)]{chandrasekaran}
Venkatesa Chandrasekaran.
\newblock An algebraic quantization of gravity from the null cone, 2026.
\newblock URL \url{https://arxiv.org/html/2611.34924v1}.
\newblock Version 1, submitted 25 November 2026.

\bibitem[{Anonymous}(2026)]{uv_obstruction}
{Anonymous}.
\newblock Ultraviolet obstructions to gravitational clocks in null-cone quantum
  gravity.
\newblock Tagged preprint, 2026.
\newblock URL \url{https://doi.org/10.5281/zenodo.24563185}.
\newblock Version 0.1.0-candidate.

\end{thebibliography}
\end{document}